\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Pb}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\osc}{osc}

\title{The Worst-Case Consensus Time of the Asynchronous\\ DeGroot Dynamics with Random Opinions\\ on Graphs of Bounded Degree}
\hypersetup{pdftitle={The Worst-Case Consensus Time of the Asynchronous DeGroot Dynamics with Random Opinions on Graphs of Bounded Degree},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In the asynchronous DeGroot dynamics every vertex of a connected graph holds an opinion, and at rate $1$ it replaces this opinion by the average of the opinions of its neighbours. Let the initial opinions be independent and identically distributed in $[0,1]$, let the graph have $n$ vertices and degrees at most $D$, and let $\tau_\eps$ be the first time at which all opinions lie within $\eps$ of each other. The previous best bound is $\E\tau_\eps\le(\log n/\eps)^C$ with an unspecified universal constant $C$. We show:
\begin{itemize}[leftmargin=1.5em]
\item $\E\tau_\eps\le C(D)\,\eps^{-4}\log^2n$ for all $n\ge2$ and all $\eps\in(0,1]$.
\item This order is attained on the cycle with opinions $0$ and $1$ of equal probability, for large $n$ and $n^{-1/9}\le\eps\le\frac1{16}$. So for a fixed $D$ both powers are optimal in this range.
\item On every infinite connected graph with degrees at most $D$, the opinion of a vertex at time $t\ge36$ differs from the mean by at least $\eps$ with probability at most $3\exp(-c\,\eps^2\sqrt t/D)$, where $c>0$ is an absolute constant.
\end{itemize}
In the proof the clocks are read backwards until a random time at which the weights of the initial opinions are well spread. From there an exponential moment of the averaged opinion is controlled by the sum of the squared weights alone.
\end{abstract}

\section{Introduction}

Let $G$ be a connected simple graph with $n\ge2$ vertices, and let every vertex $v$ hold an opinion $f_0(v)\in\R$. In the \emph{asynchronous DeGroot dynamics} every vertex has an independent Poisson clock of rate $1$. When the clock of $v$ rings, the opinion of $v$ is replaced by the average of the opinions of its neighbours. This model of opinion formation was studied in~\cite{E1}. Write $f_t(v)$ for the opinion of $v$ at time $t$, $\osc f=\max f-\min f$, and
\[
\tau_\eps=\inf\{t\ge0:\osc f_t\le\eps\}
\]
for the \emph{$\eps$-consensus time}. Since $\osc f_t$ does not increase in $t$, $\{\tau_\eps>t\}=\{\osc f_t>\eps\}$.

For starts that are chosen in the worst way the consensus time is governed by the relaxation time of the random walk on $G$, and it is a power of $n$ on many graphs~\cite{E1}. Random starts lead to a consensus much faster. Let the initial opinions be independent and identically distributed in $[0,1]$ with mean $\mu$. Theorem~1.3 of~\cite{E1} states that
\[
\E\tau_\eps\le\Bigl(\frac{\log n}\eps\Bigr)^C
\]
for a universal constant $C$, if $n$ is large in terms of the maximal degree. The constant is not specified. By Claim~6.3 of~\cite{E1}, $\E\tau_\eps$ is at least of order $\eps^{-4}\log^2n$ on the cycle, for normally distributed opinions and $\eps\ge n^{-1/9}$. We show that this is the true order of the worst case among graphs of bounded degree.

\begin{theorem}[consensus time]\label{time}
There is a constant $C(D)$ such that for every connected graph with $n\ge2$ vertices and degrees at most $D$, and for every $\eps\in(0,1]$,
\[
\E\tau_\eps\le C(D)\,\eps^{-4}\log^2n .
\]
Let $a_0=\sqrt{112D\log n/(c_*n)}$ with $c_*=1/44288$. If $\eps<a_0\le1$, then $\E\tau_\eps\le C(D)\,n^2(1+\log(a_0/\eps))$.
\end{theorem}

\begin{theorem}[sharpness]\label{sharp}
On the cycle with $n$ vertices let the initial opinions be independent and uniform on $\{0,1\}$. There are an absolute constant $c>0$ and a number $n_0$ with $\E\tau_\eps\ge c\,\eps^{-4}\log^2n$ for all $n\ge n_0$ and $n^{-1/9}\le\eps\le\frac1{16}$.
\end{theorem}

Theorem~\ref{time} follows from a bound for a single vertex. Put
\[
K(t)=3\sqrt t+\frac{2t}n .
\]

\begin{theorem}[one opinion]\label{local}
Let $G$ have $n\ge4$ vertices and degrees at most $D$. For $t\ge36$, every vertex $o$ and every $\eps\in(0,1]$,
\[
\Pb(|f_t(o)-\mu|\ge\eps)\le e^{-2K(t)}+2\exp\Bigl(-\frac{c_*\,\eps^2\,t}{D\,K(t)}\Bigr).
\]
On an infinite connected graph with degrees at most $D$, for $t\ge36$ and $\eps\in(0,1]$,
\[
\Pb(|f_t(o)-\mu|\ge\eps)\le3\exp\Bigl(-\frac{c_*}3\cdot\frac{\eps^2\sqrt t}D\Bigr).
\]
\end{theorem}

The order $\eps^2\sqrt t$ of the exponent is attained on the infinite line, see~\eqref{lower}.

\paragraph{The difficulty and the idea.} The opinion $f_t(o)$ is an average of the initial opinions with random weights $m_t(v)$ that depend on the clocks only. Given the clocks, a standard bound for sums of independent variables needs $\sum_vm_t(v)^2$ to be at most of order $\eps^2/\log n$ with probability $1-1/n$. At a fixed time this loses powers of $\log n$. If a binary tree with $k$ vertices hangs on a long line, $k$ is large enough and the root of the tree does not ring for a time of order $k$, which has probability at least $e^{-Ck}$, then almost all of the weight in the tree collects in the root, and $\sum_vm_t(v)^2$ is much larger than usual.

But the weights do not stay collected. We read the clocks backwards from time $t$ and measure the weights by the quadratic form of the resolvent $(1/t+L)^{-1}$ of the Laplacian $L$. It is at most of order $\sqrt t$ at the start, and each ring lowers it by about the square of the weight that is moved, up to a small error. So at some random time the sum of the squares is at most of order $1/\sqrt t$, except with probability $e^{-c\sqrt t}$ (on a finite graph, for $t$ up to order $n^2$). From this time on we read the dynamics forwards. Lemma~\ref{fwd} bounds the exponential moment of the averaged opinion after any further time by the sum of the squares at the start. Its proof adds a second term to the exponent, which measures how rough the weighted opinions are. This term also takes care of the alternating patterns on bipartite graphs, where a ring can change an opinion although all neighbours agree.

\paragraph{Related work.} For the variant in which the two ends of an edge average, the bound $C\log^2n/\eps^4$ for all connected graphs, a bound $3\exp(-\eps^2\sqrt t/12)$ for one opinion on infinite graphs and the sharpness of both on the cycle are shown in~\cite{E2}. Theorems~\ref{time} to~\ref{local} are the counterparts for the DeGroot dynamics. In edge averaging a ring never increases the sum of the squared weights, and in the DeGroot dynamics it can. Edge averaging with unbounded opinions is studied in~\cite{Z}, and nonlinear versions of the DeGroot dynamics with starts chosen in the worst way in~\cite{G}. To our knowledge the three theorems are new; for normally distributed opinions the lower bound on the cycle is from~\cite{E1}.

\paragraph{Scope.} The results are for undirected graphs and bounded opinions. The polylogarithmic bound of~\cite{E1} also covers directed Eulerian graphs. Without a bound on the degrees the consensus time can be a power of $n$~\cite{E1}. Theorem~\ref{sharp} is about the cycle; on other graphs the consensus time can be shorter. The constants are not optimized, and the bounds become nontrivial only for very large $t$ and $n$.

\section{Notation}

Let $\pi(v)$ be the degree of $v$, $P$ the transition matrix of the simple random walk, and $L=I-P$. Put $\ip fg=\sum_v\pi(v)f(v)g(v)$ and $|f|^2=\ip ff$. The operator $L$ is self-adjoint for $\ip\cdot\cdot$ with $0\le L\le2$, and $P(v,v)=0$. A ring at $v$ replaces $f(v)$ by $Pf(v)$, so it changes $f$ into $f-(Lf)(v)\one_v$. We write $\log$ for the natural logarithm.

\emph{Backward weights.} Fix $o$ and $t$ and read the clocks backwards from time $t$. Let $m_0=\one_o$. When $v$ rings, the weight $m(v)$ is moved to the neighbours of $v$ in equal parts. Then for all $0\le s\le t$
\begin{equation}\label{dual}
f_t(o)=\sum_vm_s(v)f_{(t-s)-}(v),
\end{equation}
where $m_s$ is right-continuous in $s$ and depends only on the clocks in $[t-s,t]$, and $f_{u-}$ is the field just before time $u$, with $f_{0-}=f_0$. Let $q_s=m_s/\pi$ and
\[
Q_s=|q_s|^2=\sum_v\frac{m_s(v)^2}{\pi(v)} .
\]
By reversibility a ring at $v$ changes $q$ into $q-q(v)L\one_v$.

\section{The weights spread out at some random time}

\begin{lemma}\label{green}
Let $t\ge1$ and $G_t=(1/t+L)^{-1}$. Then $G_t\one_v(v)/\pi(v)\le K(t)$ for all $v$.
\end{lemma}
\begin{proof}
Let $g=G_t\one_v/\pi(v)\ge0$. Then $(1/t+L)g=\one_v/\pi(v)$, so $\sum_u\pi(u)g(u)=t$, and
\[
g(v)=\ip g{(1/t+L)g}\ge\ip g{Lg}=\sum_{\{x,y\}}(g(x)-g(y))^2,
\]
where the sum is over the edges. Let $r=\min(\lfloor\sqrt t\rfloor,n-1)$. The ball of radius $r$ about $v$ has at least $r+1$ vertices, so $g(w)\le t/(r+1)$ for one of them. By the Cauchy-Schwarz inequality along a path of length at most $r$,
\[
g(v)-g(w)\le\sqrt{r\,g(v)}\le\tfrac r2+\tfrac12g(v),
\]
so $g(v)\le2t/(r+1)+r$. This is at most $3\sqrt t$ if $r=\lfloor\sqrt t\rfloor$, and at most $2t/n+\sqrt t$ if $r=n-1\le\sqrt t$.
\end{proof}

\begin{lemma}\label{back}
Let $n\ge4$, $t\ge36$ and $K=K(t)$. Then $\Pb(Q_s>16K/t\text{ for all }s\in[0,t])\le e^{-2K}$.
\end{lemma}
\begin{proof}
We have $K\le\frac t2+\frac t2=t$. Let $H_s=\ip{q_s}{G_tq_s}\ge0$.

\emph{Upper bound.} $G_t$ is positive definite, so by the Cauchy-Schwarz inequality and Lemma~\ref{green} the numbers $\ip{\one_u/\pi(u)}{G_t\one_v/\pi(v)}$ are at most $K$. Since $H=\sum_{u,v}m(u)m(v)\ip{\one_u/\pi(u)}{G_t\one_v/\pi(v)}$ and $\sum_vm(v)=1$, we get $H_s\le K$ for all $s$.

\emph{Change at a ring.} We have $LG_t=I-G_t/t$, and $LG_tL=L-LG_t/t$ with a nonnegative operator $LG_t$. So a ring at $v$ changes $H$ by
\begin{align*}
-2q(v)\ip{\one_v}{LG_tq}&+q(v)^2\ip{\one_v}{LG_tL\one_v}\\
&\le-2\pi(v)q(v)^2+\tfrac2tm(v)(G_tq)(v)+\pi(v)q(v)^2=-y_v+z_v,
\end{align*}
where $y_v=\pi(v)q(v)^2$ and $z_v=\frac2tm(v)(G_tq)(v)$. Here $0\le y_v\le m(v)^2\le1$, $z_v\ge0$, $\sum_vy_v=Q$ and $\sum_vz_v=2H/t\le2K/t\le2$.

\emph{Exponential moment.} Let $x_v=(z_v-y_v)/4\in[-\frac14,\frac12]$. Then $e^{x_v}\le1+x_v+x_v^2$ and $x_v^2\le(y_v^2+z_v^2)/16\le(y_v+2z_v)/16$. So the generator applied to $e^{H/4}$ is at most $e^{H/4}$ times
\[
\sum_v(x_v+x_v^2)\le-\tfrac3{16}Q+\tfrac38\cdot\tfrac{2K}t ,
\]
which is at most $-\frac94K/t$ as long as $Q>16K/t$. Hence
\[
\E\bigl[e^{H_t/4};\,Q_s>16K/t\text{ on }[0,t]\bigr]\le e^{K/4}e^{-9K/4}=e^{-2K}.\qedhere
\]
\end{proof}

\section{An exponential moment from the squares of the weights}

\begin{lemma}\label{fwd}
Let $q:V\to[0,\beta]$. Let $(g_s)$ be the dynamics started from independent values $g_0(v)$ with mean zero that lie in one common interval of length $1$ containing $0$. For every $r\ge0$ and every real $\lambda$ with $|\lambda|\beta\le1/(16D)$,
\[
\E\exp(\lambda\ip q{g_r})\le\exp(173\,D\lambda^2|q|^2).
\]
\end{lemma}
\begin{proof}
All $g_s$ lie in the interval, so $|g|\le1$, and $l=Lg=g-Pg$ satisfies $|l|\le1$. Let $w_s=e^{-(r-s)L}q$ for $0\le s\le r$. Then $0\le w_s\le\beta$, $|w_s|\le|q|$, $\frac{d}{ds}w_s=Lw_s$ and $w_r=q$. Put $k_s=w_sg_s$, $C=16D$ and
\[
M_s=\ip{w_s}{g_s},\qquad V_s=\ip{k_s}{Lk_s}\ge0,\qquad Y_s=\lambda M_s+C\lambda^2V_s .
\]
Let $\Gamma(v)=\sum_uP(v,u)(w(u)-w(v))^2$. Then $\sum_v\pi(v)\Gamma(v)=2\ip w{Lw}$, $(Lw)^2\le\Gamma$ and $\Gamma\le\beta^2$. Moreover
\[
Lk(v)=w(v)l(v)-e(v),\qquad e(v)=\sum_uP(v,u)(w(u)-w(v))g(u),\qquad e(v)^2\le\Gamma(v).
\]

\emph{Ring at $v$.} The value $g(v)$ changes by $-l(v)$. So $M$ changes by $-\pi wl$, and $V$ changes by
\[
-2\pi wl\,Lk+\pi w^2l^2=-\pi w^2l^2+2\pi wle\le-\tfrac12\pi w^2l^2+2\pi\Gamma ,
\]
with all functions taken at $v$.

\emph{Between rings.} $\frac{d}{ds}M=\ip{Lw}g=\ip wl$, which cancels the sum of the changes of $M$ at rings. And
\[
\tfrac{d}{ds}V=2\ip{gLw}{wl-e}\le\sum_v\pi\bigl(\tfrac14w^2l^2+4(Lw)^2+(Lw)^2+e^2\bigr)\le\sum_v\pi\bigl(\tfrac14w^2l^2+6\Gamma\bigr).
\]

\emph{Second order.} The change of $Y$ at a ring at $v$ is at most
\[
x_v=-\lambda\pi wl+C\lambda^2\bigl(-\tfrac12\pi w^2l^2+2\pi\Gamma\bigr).
\]
Since $|\lambda|w\le|\lambda|\beta\le1/(16D)$ and $\pi\le D$, we have $|x_v|\le\frac1{16}+\frac1{32}+\frac18<1$, so $e^{x_v}-1\le x_v+x_v^2$. By $(a+b+c)^2\le3(a^2+b^2+c^2)$,
\[
x_v^2\le3\lambda^2\Bigl(D+\frac{C^2D}{4(16D)^2}\Bigr)\pi w^2l^2+3\lambda^2\,\frac{4C^2D}{(16D)^2}\,\pi\Gamma=\lambda^2\bigl(\tfrac{15}4D\,\pi w^2l^2+12D\,\pi\Gamma\bigr).
\]

\emph{Sum.} In the drift of $e^Y$, divided by $e^Y$, the coefficient of $\lambda^2\sum_v\pi w^2l^2$ is at most $C(-\frac12+\frac14)+\frac{15}4D=-\frac D4<0$, and that of $\lambda^2\sum_v\pi\Gamma$ is at most $C(2+6)+12D=140D$. So the drift of $e^Y$ is at most $280D\lambda^2\ip{w_s}{Lw_s}e^Y$. Since $\frac{d}{ds}|w_s|^2=2\ip{w_s}{Lw_s}$, integration over $[0,r]$ gives
\[
\E e^{Y_r}\le\exp(140D\lambda^2|q|^2)\,\E e^{Y_0} .
\]

\emph{Start.} We have $V_0\le2|k_0|^2\le2|q|^2$. By Hoeffding's lemma $\E e^{\lambda M_0}\le\exp(\lambda^2\sum_v\pi^2w_0^2/8)\le\exp(D\lambda^2|q|^2/8)$. So $\E e^{Y_0}\le\exp((32+\frac18)D\lambda^2|q|^2)$. Since $V_r\ge0$ and $M_r=\ip q{g_r}$, the claim follows from $140+32+\frac18\le173$.
\end{proof}

\section{One opinion: proof of Theorem~\ref{local}}

\emph{Finite graphs.} Let $K=K(t)$, $b=16K/t$ and $\sigma=\inf\{s:Q_s\le b\}$. By Lemma~\ref{back}, $\sigma\le t$ outside an event of probability at most $e^{-2K}$. The time $\sigma$ is a stopping time for the clocks read backwards, and $Q$ is right-continuous, so $Q_\sigma\le b$. On $\{\sigma\le t\}$, given the clocks that were read up to $\sigma$, the field $g=f_{(t-\sigma)-}-\mu$ is the dynamics after time $t-\sigma$ with fresh clocks and independent centred initial values, by the strong Markov property.

Put $\beta=2b/\eps$, $q^1=\min(q_\sigma,\beta)$ and $q^2=q_\sigma-q^1\ge0$. Then $|q^1|^2\le b$ and
\[
\sum_v\pi q^2\le\sum_v\pi q_\sigma\one\{q_\sigma>\beta\}\le\frac{Q_\sigma}\beta\le\frac\eps2 .
\]
By~\eqref{dual}, $f_t(o)-\mu=\ip{q^1}g+\ip{q^2}g$ with $|\ip{q^2}g|\le\eps/2$. By Lemma~\ref{fwd} and Markov's inequality
\[
\Pb\bigl(\ip{q^1}g\ge\tfrac\eps2\,\big|\,\sigma,q_\sigma\bigr)\le\exp\bigl(-\tfrac12\lambda\eps+173Db\lambda^2\bigr).
\]
Take $\lambda=\eps/(692Db)$. This is allowed, since $\lambda\beta=1/(346D)\le1/(16D)$. The bound is
\[
\exp\Bigl(-\frac{\eps^2}{2768Db}\Bigr)=\exp\Bigl(-\frac{c_*\eps^2t}{DK}\Bigr).
\] The same holds for the lower tail.

\emph{Infinite graphs.} The set of vertices whose clocks or initial opinions influence $f_t(o)$ is almost surely finite, since it is dominated by a branching process with bounded offspring and rate $1$. Apply the finite bound to the ball of radius $R$ about $o$ with its induced graph, which is connected, has degrees at most $D$ and at least $R+1$ vertices. Its opinion at $o$ agrees with $f_t(o)$ as soon as the influence set lies in the ball of radius $R-1$. For $R\to\infty$ we have $K\to3\sqrt t$, which gives the bound $e^{-6\sqrt t}+2\exp(-\frac{c_*}3\eps^2\sqrt t/D)$. The first term is smaller than $\exp(-\frac{c_*}3\eps^2\sqrt t/D)$.\qed

\begin{corollary}\label{indep}
The bounds of Theorem~\ref{local} hold with $\eps/2$ in place of $\eps$ for $\Pb(|g_t(o)|\ge\eps)$, if the dynamics $(g_t)$ starts from independent values $g_0(v)$ with mean zero and $|g_0(v)|\le1$, which need not have the same law.
\end{corollary}
\begin{proof}
The proof of Theorem~\ref{local} uses only that the initial values are independent and centred and lie in one interval of length $1$ that contains $0$. Apply it to $g/2$.
\end{proof}

\section{Consensus time: proof of Theorem~\ref{time}}

\begin{lemma}\label{worst}
For every start with values in $[0,1]$ and every $\eps\in(0,1]$, $\E\tau_\eps\le\frac{Dn^2}2\bigl(1+\log\frac{Dn^2}{\eps^2}\bigr)$.
\end{lemma}
\begin{proof}
Let $U(f)=\ip f{Lf}$, the sum of $(f(x)-f(y))^2$ over the edges. A ring at $v$ lowers $U$ by exactly $\pi(v)(Lf(v))^2$. So the drift of $U$ is $-|Lf|^2\le-\gamma U$, where $\gamma$ is the smallest nonzero eigenvalue of $L$. Let $\Pi=\sum_v\pi(v)\le Dn$ and let $\bar f$ be the mean of $f$ with weights $\pi$. Then
\[
\Pi\,|f-\bar f|^2=\tfrac12\sum_{u,v}\pi(u)\pi(v)(f(u)-f(v))^2\le\tfrac12\Pi^2(n-1)U,
\]
so $\gamma\ge2/(Dn^2)$. Also $\osc(f)^2\le(n-1)U$ and $U(f_0)\le Dn/2$. Hence
\begin{equation}\label{tail}
\Pb(\tau_\eps>s)\le n\eps^{-2}\E U(f_s)\le\Lambda e^{-\gamma s},\qquad\Lambda=\frac{Dn^2}{2\eps^2},
\end{equation}
and $\E\tau_\eps\le\int_0^\infty\min(1,\Lambda e^{-\gamma s})\,ds\le(1+\log^+\Lambda)/\gamma$.
\end{proof}

Let $C_1=168/c_*$ and $T(\eps)=(C_1D\eps^{-2}\log n)^2$.

\emph{Case A: $a_0\le\eps\le1$.} Then $n\ge4$, since $a_0>1$ for $n\le3$. Let $T=T(\eps)\ge36$. If $\osc f_T>\eps$, then $|f_T(o)-\mu|>\eps/2$ for some $o$. By Theorem~\ref{local}
\[
\Pb(\osc f_T>\eps)\le n\Bigl(e^{-2K(T)}+2\exp\Bigl(-\frac{c_*\eps^2T}{4DK(T)}\Bigr)\Bigr),\qquad\frac T{K(T)}\ge\min\Bigl(\frac{\sqrt T}6,\frac n4\Bigr).
\]
Here $c_*\eps^2\sqrt T/(24D)=c_*C_1\log n/24=7\log n$. Also $c_*\eps^2n/(16D)\ge7\log n$, because $\eps\ge a_0$, and $2K(T)\ge6\sqrt T\ge7\log n$. So
\begin{equation}\label{caseA}
\Pb(\tau_\eps>T)\le3n^{-6}.
\end{equation}
By Lemma~\ref{worst}, applied from time $T$ on,
\[
\E\tau_\eps\le T+3n^{-6}\,\frac{Dn^2}2\Bigl(1+\log\frac{Dn^2}{\eps^2}\Bigr)\le C(D)\,\eps^{-4}\log^2n ,
\]
because $\eps\ge a_0\ge n^{-1/2}$ makes the second term at most $C(D)$.

\emph{Case B: $\eps<a_0\le1$.} Let $x=a_0/\eps>1$ and $t_1=T(a_0)=\frac94n^2$. By~\eqref{caseA} for $a_0$, the event $A=\{\osc f_{t_1}\le a_0\}$ has $\Pb(A^c)\le3n^{-6}$. On $A$ let $h_t=f_t-f_{t_1}(o')$ for $t\ge t_1$, with a fixed vertex $o'$. Then $|h_t(v)|\le a_0$ for all $v$, and $|h_{t_1}|^2\le Dna_0^2$. The drift of $|h|^2$ is $-2\ip h{Lh}+|Lh|^2$ and that of $U$ is $-|Lh|^2$. So the drift of $|h|^2+U$ is $-2U$. Since $|h|^2+U\le3|h|^2$ and $U$ does not increase,
\[
\E[U(f_{t_1+n^2})\mid A]\le\frac{3Dna_0^2}{2n^2}=\frac{3Da_0^2}{2n} .
\]
As in~\eqref{tail}, for $s\ge0$
\[
\Pb(\tau_\eps>t_1+n^2+s\mid A)\le\tfrac32Dx^2e^{-\gamma s},
\]
so $\E[\tau_\eps\mid A]\le\frac{13}4n^2+\frac{Dn^2}2\bigl(1+\log(\frac32Dx^2+1)\bigr)\le C(D)\,n^2(1+\log x)$. On $A^c$, Lemma~\ref{worst} from time $t_1$ on adds at most
\[
3n^{-6}\Bigl(t_1+\frac{Dn^2}2\Bigl(1+\log\frac{Dn^2}{a_0^2}+2\log x\Bigr)\Bigr)\le C(D)(1+\log x).
\]
So $\E\tau_\eps\le C(D)\,n^2(1+\log x)$. On the other hand,
\[
\eps^{-4}\log^2n=x^4a_0^{-4}\log^2n=x^4n^2\Bigl(\frac{c_*}{112D}\Bigr)^2\qquad\text{and}\qquad1+\log x\le x^4,
\]
so $\E\tau_\eps\le C(D)\,\eps^{-4}\log^2n$ as well.

\emph{Case C: $a_0>1$.} Then $n/\log n<112D/c_*$, so $n$ is bounded in terms of $D$. Lemma~\ref{worst} gives $\E\tau_\eps\le C(D)(1+\log(1/\eps))\le C'(D)\,\eps^{-4}\log^2n$, since $n\ge2$.\qed

\section{The cycle: proof of Theorem~\ref{sharp}}

\emph{One vertex.} Consider the cycle, so $D=2$, and let $\eps\le\frac1{16}$ and $36\le t\le n/2$. Let $R=\lceil4\sqrt t\rceil$ and let $B$ be the set of the vertices at distance at most $R$ from $o$. Let $\Pb'$ be the law in which the $f_0(v)$, $v\in B$, are independent with $\Pb'(f_0(v)=1)=\frac12+2\eps$, and everything else is unchanged. Under $\Pb'$
\[
f_t(o)=\tfrac12+2\eps\,m_t(B)+\sum_vm_t(v)g_0(v),
\]
where the $g_0(v)$ are independent and centred with $|g_0(v)|\le1$, and $m_t$ are the backward weights. The expected value of $m_t(B^c)$ is the probability that the random walk with rate $1$ is at distance larger than $R$ at time $t$. This is at most $t/R^2\le\frac1{16}$. So $\Pb'(m_t(B)<\frac34)\le\frac14$. We have $K(t)\le3\sqrt t+1\le4\sqrt t$. So by Corollary~\ref{indep}, applied with $\eps/2$, $\Pb'(|\sum_vm_tg_0|\ge\frac\eps2)\le\frac14$ if $\eps^2\sqrt t\ge A$, with an absolute constant $A$. Together, $\Pb'(f_t(o)\ge\frac12+\eps)\ge\frac12$.

The relative entropy of $\Pb'$ with respect to $\Pb$ is at most $|B|\cdot4(2\eps)^2\le16\eps^2(2R+1)\le176\,\eps^2\sqrt t$. For an event $F$, the standard inequality $\Pb(F)\ge\Pb'(F)\exp(-(\mathrm{Ent}+1/e)/\Pb'(F))$ gives
\begin{equation}\label{lower}
\Pb(f_t(o)\ge\tfrac12+\eps)\ge\tfrac1{2e}\exp(-352\,\eps^2\sqrt t)\qquad\text{if }\eps^2\sqrt t\ge A .
\end{equation}
By symmetry the same holds for $f_t(o)\le\frac12-\eps$. The argument also applies on the infinite line, for all $t\ge36$ and $\eps\le\frac1{16}$ with $\eps^2\sqrt t\ge A$. So the order of the exponent in Theorem~\ref{local} is optimal there.

\emph{Many vertices.} Let $n^{-1/9}\le\eps\le\frac1{16}$ and $\sqrt t=\eps^{-2}\log n/1408$, so that the exponential in~\eqref{lower} is $n^{-1/4}$. For large $n$ we have $\eps^2\sqrt t\ge A$ and $\log n\le t\le n^{4/9}\log^2n\le n/2$. Let $r=\lceil10t\rceil$, and let $\hat f(o)$ be the opinion of $o$ at time $t$ if only the vertices at distance less than $r$ from $o$ ring. It depends only on the clocks and initial opinions within distance $r$ of $o$. It differs from $f_t(o)$ only if the influence of the clocks, read backwards from $o$, reaches distance $r$. In each of the two directions the front of the influence moves at rate at most $1$. So this has probability at most $2\Pb(\mathrm{Poi}(t)\ge10t)\le2e^{-14t}\le2n^{-14}$.

Choose $N=\lfloor n/(2r+2)\rfloor$ vertices at mutual distance larger than $2r$; for large $n$, $N\ge\sqrt n$. Their values $\hat f$ are independent. Each of them is at least $\frac12+\eps$, and each of them is at most $\frac12-\eps$, with probability at least $n^{-1/4}/6-2n^{-14}\ge n^{-1/4}/7$. Use half of the vertices for each sign. For large $n$, with probability at least
\[
1-2\bigl(1-\tfrac17n^{-1/4}\bigr)^{(N-1)/2}-2n^{-13}\ge\tfrac12
\]
both signs occur and $\hat f=f_t$ at all chosen vertices. Then $\osc f_t\ge2\eps>\eps$, so $\tau_\eps>t$. Hence $\E\tau_\eps\ge t/2$.\qed

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}